\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.1cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{links}{RGB}{20,64,147}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,linktoc=all,
pdftitle={A quantitative converse to Bourgain's sign-sequence theorem},
pdfsubject={Sign patterns, proportional quasi-independence and Sidon constants}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\VC}{\operatorname{VC}}
\newcommand{\EE}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Kim}{K_{\mathrm{im}}}
\newcommand{\Sstar}{S_{\ast}}
\allowdisplaybreaks[1]
\title{\bfseries A quantitative converse to \mbox{Bourgain's sign-sequence theorem}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-2.8em}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 43A46. Secondary 42A55, 42C10.
\newline\textit{Key words and phrases.} Sidon sets, quasi-independence, sign rank, Riesz products.}
\endgroup
\begin{abstract}
Let $\Lambda$ be a set of characters of a compact abelian group.
Suppose that the signs of their imaginary parts satisfy a lower $\ell^1$
estimate with constant $K$. We give a direct proof of the converse to
Bourgain's sign-sequence theorem \cite{Bsign,Review} and obtain the Sidon
bound $CK^2\log(2K)$. Every finite subset of $\Lambda$ contains a
quasi-independent subset of proportion at least $c/K^2$.
For signs of trigonometric polynomials of degree at most $D$ on the circle,
the corresponding proportion is $c/(K^2\log(2D))$.
Both proportions are optimal up to absolute constants, even for positive
integer frequencies. The proof compares the number of sign patterns with
the number of distinct sums of characters.
\end{abstract}
\tableofcontents

\section{Introduction}\label{intro}
\subsection{Background and motivation}
Let $G$ be a compact abelian group with discrete dual $\Gamma=\widehat G$.
We use additive notation in $\Gamma$ and write $0$ for the trivial character.
For $\Lambda\subset\Gamma\setminus\{0\}$, denote by $S(\Lambda)$ the least
constant for which
\begin{equation}\label{sidon}
 \sum_{\gamma\in\Lambda}|a_\gamma|
 \le S(\Lambda)\sup_{x\in G}
 \left|\sum_{\gamma\in\Lambda}a_\gamma\gamma(x)\right|
\end{equation}
holds for all finitely supported complex coefficients. The set $\Lambda$
is Sidon if $S(\Lambda)<\infty$.

Suppose we know only the sign of the imaginary part of each character.
Can we still recover \eqref{sidon}? With $\sgn 0=0$, let $\Kim(\Lambda)$ be the
least $K$ for which
\begin{equation}\label{sign}
 \sum_{\gamma\in\Lambda}|b_\gamma|
 \le K\sup_{x\in G}
 \left|\sum_{\gamma\in\Lambda}
 b_\gamma\sgn(\operatorname{Im}\gamma(x))\right|
\end{equation}
holds for all finitely supported real coefficients. We allow either constant
to be infinite. Bourgain \cite{Bsign} established the forward implication.
In the formulation of D\'echamps-Gondim \cite[Theorem~3.5]{DG}, if $G$ is
connected, $\Lambda$ is Sidon and $\Lambda\cap(-\Lambda)=\varnothing$,
then \eqref{sign} holds even for complex coefficients. The restriction on
opposite characters is necessary, since their imaginary parts have opposite
signs at every point.

Pisier's review \cite{Review} records the converse question, listed as
Problem~P028 in \cite{Bank}. Does $\Kim(\Lambda)<\infty$ imply
$S(\Lambda)<\infty$? A proof must account for patterns realized arbitrarily
close to the endpoints of the two semicircles. In particular, a choice of $x$
that prescribes all the signs need not give a useful lower bound for any of
the numbers $|\operatorname{Im}\gamma(x)|$.

Eriksson \cite[Theorem~1.1]{Eriksson} gives an affirmative answer in a working
paper, with the bound $CK^{12}(\log(2K))^{9/2}$. His proof compares the
number of strict sign patterns with a packing number of a subgroup of a torus.
We compare the number of patterns directly with the cardinality of a sumset.
This gives $CK^2\log(2K)$ for the Sidon constant and also applies to a
different trigonometric polynomial at each character.
For the original semicircle test, the same upper bound follows by combining
Eriksson's packing theorem with the counting and selection arguments below.
We give this deduction in Remark~\ref{comparison}.

\subsection{Main results}
A finite set $B\subset\Gamma$ is \emph{quasi-independent} if
$\sum_{\gamma\in B}\varepsilon_\gamma\gamma=0$ with
$\varepsilon_\gamma\in\{-1,0,1\}$ forces every $\varepsilon_\gamma$ to vanish.
Equivalently, distinct subsets of $B$ have distinct sums. For a finite set $A$
write $d(A)$ for the greatest size of a quasi-independent subset of $A$.
By Pisier's arithmetic characterization \cite{Pisier}, a nonempty set
$\Lambda$ is Sidon if and only if the ratios $d(A)/|A|$ have a positive
lower bound over its nonempty finite subsets.

Fix an integer $D\ge1$. For each $\gamma\in\Lambda$, let $p_\gamma$ be a
real-valued trigonometric polynomial of degree at most $D$ on the unit circle.
Define $h_\gamma(x)=\sgn p_\gamma(\gamma(x))$. Assume that, for some $K\ge1$,
\begin{equation}\label{general}
 \sum_{\gamma\in\Lambda}|b_\gamma|\le
 K\sup_{x\in G}\left|\sum_{\gamma\in\Lambda} b_\gamma h_\gamma(x)\right|
\end{equation}
for all finitely supported real coefficients. We write $L_D=\log(2D)$.

\begin{theorem}\label{main}
Under \eqref{general}, every nonempty finite $A\subset\Lambda$ satisfies
\begin{equation}\label{proportion}
 d(A)\ge \frac{c|A|}{K^2 L_D}.
\end{equation}
Moreover,
\begin{equation}\label{constant}
 S(\Lambda)\le C K^2 L_D\log(2+K^2 L_D).
\end{equation}
Here $c,C>0$ are absolute. In particular, $\Kim(\Lambda)\le K$ implies
$S(\Lambda)\le C'K^2\log(2K)$.
\end{theorem}

\begin{theorem}\label{sharp}
For every $K\ge1$ and integer $D\ge1$, there exist a nonempty finite set
$A$ of positive integers and tests $p_\gamma$ of degree at most $D$ for which
\eqref{general} holds on $G=\T$ with $\Lambda=A$ and constant at most $K$,
while
$$
 d(A)\le\frac{C |A|}{K^2 L_D}.
$$
When $D=1$ one may take $p_\gamma(z)=\operatorname{Im}z$ for every $\gamma$.
\end{theorem}

Theorem~\ref{sharp} determines the order of the proportion in
\eqref{proportion}. The growth of the Sidon constant is a separate question.
For the original test we conjecture that the largest possible Sidon constant
has order $K^2$ as $K$ tends to infinity. We state the precise extremal
problem in Conjecture~\ref{conj:quadratic} and explain why the examples
in Theorem~\ref{sharp} do not supply a quadratic lower bound.

The finite estimate behind Theorem~\ref{main} concerns the set
$$
 \Sigma_D(A)=\left\{\sum_{\gamma\in A}k_\gamma\gamma:
             k_\gamma\in\{0,\ldots,D\}\right\}.
$$
Resolve zero values by a fixed binary choice for each coordinate.
In Proposition~\ref{walsh} we prove that the resulting family $\mathcal V(A)$
of sign patterns satisfies
$$
 |\mathcal V(A)|\le|\Sigma_D(A)|^2.
$$
Inequality~\eqref{patternbound} answers the fixed-power question in \cite[Section~8(b)]{Hunt}
for $D=1$. In particular, if all binary patterns occur on a nonempty $A$
in that case, then $d(A)>|A|/25$. The comparison uses a factorization into
half-angle sines. It requires no lower bound on the distance of the witnesses
from a zero of a test.

\subsection{Organization}
Section~\ref{patterns} proves the pattern bound and counts sums by compressing
their representations. Section~\ref{entropy} passes from shattered sets to
\eqref{proportion}. In Section~\ref{riesz} we use weighted selection and a Riesz
product to prove \eqref{constant}. Section~\ref{examples} proves
Theorem~\ref{sharp}. Section~\ref{extremal} discusses the Sidon constant for
the semicircle test.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item The circle $\T=\R/\Z$ is identified with the unit circle by
$t\mapsto e^{2\pi i t}$. Haar measures have total mass one.
\item The suprema in \eqref{sign} and \eqref{general} are pointwise.
We use $\sgn 0=0$ except when a binary convention is specified explicitly.
\item Logarithms are natural unless a base is indicated. We write $U\lesssim V$
if $U\le CV$ for an absolute constant $C$, and $U\sim V$ if both
$U\lesssim V$ and $V\lesssim U$ hold.
\end{itemize}

\section{Sign patterns and sums of characters}\label{patterns}

\subsection{An orthogonal sign matrix}
The sign matrix constructed below consists of columns of a Walsh matrix, up to
changes of sign. We need the following special case of Forster's sign-rank
inequality \cite{Forster} and include the proof to keep track of the two
matrix dimensions.

\begin{lemma}\label{forster}
Let $M$ be a real $R\times Q$ matrix with no zero entry. If its entrywise
sign matrix $H$ satisfies $H^\top H=R I_Q$, then $\rank M\ge\sqrt Q$.
\end{lemma}

\begin{proof}
Let $r=\rank M$. Factor $M_{ij}=\langle u_i,v_j\rangle$ with
$u_i,v_j\in\R^r$.
Since $Q\le R$, the assertion holds if $r=R$. Otherwise perturb the $u_i$
so that every $r$ of them are independent while preserving the signs of
all the inner products. This is possible by avoiding finitely many proper
determinantal zero sets in a sufficiently small open neighborhood.

We explain why there is an invertible $T$ such that the unit vectors
$x_i=Tu_i/\norm{Tu_i}$ satisfy
\begin{equation}\label{isotropic}
 \sum_i x_i x_i^\top=(R/r)I_r.
\end{equation}
Minimize $\prod_i\norm{Tu_i}$ subject to $\det T=1$.
Let $s_1\ge\cdots\ge s_r$ be the singular values of $T$.
For every $j$ and every $j$-dimensional subspace, at most $r-j$ of
the $u_i$ can have projection length less than a fixed $c_0>0$,
uniform over these subspaces. Otherwise compactness would place $r-j+1$
of the vectors in a subspace of dimension $r-j$.
Apply this observation to the top $j$ right singular directions.
In increasing order of the lengths $\norm{Tu_i}$, the $(r-j+1)$st
length is at least $c_0s_j$. Hence the product is at least
$c_0^R s_1^{R-r}\prod_j s_j=c_0^R s_1^{R-r}$.
Since $R>r$, the sublevel sets are bounded and closed in the space of
matrices. At a minimizer, differentiation along $\exp(tB)T$ for every
symmetric trace-zero matrix $B$ gives
$$
 0=\left.\frac{d}{dt}\right|_{t=0}\sum_i\log\norm{\exp(tB)Tu_i}
 =\operatorname{tr}\left(B\sum_i x_i x_i^\top\right).
$$
Thus the sum in \eqref{isotropic} is a scalar matrix. Its trace is $R$.

Normalize $T^{-\top}v_j$ to unit length and call the result $y_j$.
The signs of $\langle x_i,y_j\rangle$ are $H_{ij}$.
Let $X,Y$ have rows $x_i^\top,y_j^\top$, respectively. Using the
Frobenius norm and the operator norm, we obtain
$$
 \frac{RQ}{r}=\sum_{i,j}\langle x_i,y_j\rangle^2
 \le\sum_{i,j}H_{ij}\langle x_i,y_j\rangle
 \le\norm{X}_{\rm F}\norm{H}_{\rm op}\norm{Y}_{\rm F}
 =R\sqrt Q .
$$
This gives $r\ge\sqrt Q$.
\end{proof}

\subsection{Half-angle factorization}
Fix a finite $A\subset\Gamma$ and tests of degree at most $D$ as in
Section~\ref{intro}. For each $\gamma\in A$, choose a value in $\{-1,1\}$
for the sign at every zero of $p_\gamma$. This choice may depend on $\gamma$
but is independent of $x$. Let $\mathcal V(A)\subset\{-1,1\}^A$ consist of
the resulting vectors as $x$ ranges over $G$. We do not assume
\eqref{general} in this section.

\begin{proposition}\label{walsh}
For any such tests and any fixed choices at their zeros,
\begin{equation}\label{patternbound}
                      |\mathcal V(A)|\le|\Sigma_D(A)|^2.
\end{equation}
\end{proposition}

\begin{proof}
Choose one witness in $G$ for each pattern. Adding a sufficiently small
constant to each test, of the prescribed sign at zero, makes all the values
at the witnesses nonzero without changing their binary signs.
The choices are simultaneous because there are only finitely many
witnesses. We work with the perturbed polynomials in the rest of the proof.

A nonzero real trigonometric polynomial of degree at most $D$ changes sign
at an even number $2d_\gamma\le2D$ of points on the circle.
Split these points into two sets of size $d_\gamma$ and form the two
products $F_\gamma(\theta)$ and $G_\gamma(\theta)$ of the corresponding
factors $\sin((\theta-\alpha)/2)$, where $\alpha$ ranges over the angles
of the points in each set. Adjust one real sign so that the sign of
$F_\gamma G_\gamma$ at the witnesses is the desired sign.
Indeed, the product has precisely the same sign changes around the circle.
Zeros without a sign change need no factor. Empty products are allowed.

For each witness $x$ choose angles $\theta_\gamma(x)$ with
$e^{i\theta_\gamma(x)}=\gamma(x)$. Construct a real matrix with rows indexed by
subsets $I\subset A$ and columns by the witnesses, with entries
\begin{equation}\label{matrix}
 M_{I,x}=\prod_{\gamma\in I}F_\gamma(\theta_\gamma(x))
         \prod_{\gamma\in A\setminus I}G_\gamma(\theta_\gamma(x)).
\end{equation}
At a witness for the pattern $\epsilon$, the signs of $F_\gamma$ and
$G_\gamma$ have product $\epsilon_\gamma$. Factoring out the sign of
$\prod_{\gamma\in A}G_\gamma(\theta_\gamma(x))$ from the sign column
therefore leaves the Walsh column
$(\prod_{\gamma\in I}\epsilon_\gamma)_{I\subset A}$.
Two distinct sign columns are orthogonal, since the scalar product of the underlying
Walsh columns is $\prod_{\gamma\in A}(1+\epsilon_\gamma\epsilon'_\gamma)$.
Lemma~\ref{forster} gives $\rank M\ge|\mathcal V(A)|^{1/2}$.

Now multiply column $x$ by
$\prod_{\gamma\in A}e^{i d_\gamma\theta_\gamma(x)/2}$.
For either of the two half-angle products, the corresponding factor converts
each sine to a linear polynomial in $e^{i\theta}$ by the identity
$$
 e^{i\theta/2}\sin((\theta-\alpha)/2)
       =\frac{e^{-i\alpha/2}e^{i\theta}-e^{i\alpha/2}}{2i}.
$$
Consequently every row is a linear combination of the evaluation rows
of characters in $\Sigma_D(A)$. No single-valued choice of a square root
character is required. Column scaling preserves complex rank, which for the
original real matrix equals real rank. This proves \eqref{patternbound}.
\end{proof}

\subsection{Counting additive representations}

\begin{lemma}\label{compress}
Let $N=|A|$ and $d=d(A)>0$. Then
$$
 |\Sigma_D(A)|\le \sum_{j=0}^d\binom Nj\binom{DN}j
    \le (e^2 D N^2/d^2)^d .
$$
\end{lemma}
\begin{proof}
For each element of $\Sigma_D(A)$ choose a representation with
nonnegative integer coefficients of sum at most $DN$ and minimum support.
The individual coefficients are now allowed to exceed $D$.
If the support is not quasi-independent, two disjoint subsets $P,Q$
of the support have the same sum, where $|P|\ge|Q|$ and $P$ is nonempty.
Subtract the least coefficient on $P$ from every coefficient on $P$
and add it to every coefficient on $Q$. The total does not increase, the
group element is unchanged and the support decreases.
This is the subset sum compression used in~\cite{Lewko,Hunt}.

For a support of size $j$, the number of positive integer vectors with
sum at most $DN$ is $\binom{DN}j$, by recording successive partial sums.
For the final bound use
$\sum_{j\le d}\binom Mj\le(e M/d)^d$ for $M=N,DN$,
obtained by evaluating $(1+z)^M$ at $z=d/M$.
\end{proof}

\section{Proportional extraction}\label{entropy}

\subsection{Shattering and quasi-independence}
Fix a nonempty finite $A\subset\Lambda$ and write $N=|A|$.
A family of binary vectors shatters a coordinate set if its restrictions
to those coordinates realize all patterns. Its Vapnik--Chervonenkis dimension, denoted by $\VC$, is the largest size
of a shattered set.
If $A$ is nonempty and shattered, Proposition~\ref{walsh} and Lemma~\ref{compress}
give, with $x=d(A)/|A|$,
\begin{equation}\label{ineq}
                  \tfrac12\log 2\le x(2+\log D+2\log(1/x)).
\end{equation}
For $D=1$ this implies $x>1/25$. Indeed $x\log(e/x)$ is increasing on
$(0,1]$, and $(25e)^4<75^4<2^{25}$.
In general the right side of \eqref{ineq} is increasing for $0<x\le1$.
For $x\le1/(64L_D)$ it is at most
$$
 \frac{2+L_D+2\log(64 L_D)}{64L_D}<\tfrac12\log2 ,
$$
where the displayed fraction decreases for $L_D\ge\log2$.
If $F\subset A$ is shattered, its sign patterns are precisely the restrictions
of the patterns on $A$, and $d(F)\le d(A)$. Hence
\begin{equation}\label{vcbound}
             v=\VC(\mathcal V(A))\le64 L_D\,d(A).
\end{equation}

\subsection{A multiscale estimate}

A count of all patterns at a single scale would introduce a logarithm in
the extraction bound. We instead approximate the patterns at successive
scales in normalized Hamming distance, the fraction of coordinates on which
two vectors differ.
If a family of VC dimension $v$ contains $M$ vectors at pairwise distances
greater than $\delta$, where $0<\delta\le1$, then
\begin{equation}\label{pack}
                         M\le(5e/\delta)^{2v}.
\end{equation}
The case $M=1$ is immediate. If $M>1$ then $v\ge1$. Sample $k=\lceil3\log M/\delta\rceil$ coordinates uniformly with
replacement. A given pair agrees on this sample with probability at most
$e^{-k\delta}$. A union bound gives a sample on which all the restrictions
are distinct. Repetitions of a coordinate cannot increase VC dimension.
If $k<v$, then $M\le2^k$ gives \eqref{pack} directly.
For $k\ge v$ the Sauer--Shelah bound~\cite{Sauer} gives
$M\le\sum_{j\le v}\binom kj\le(ek/v)^v$.
As $k\le5\log M/\delta$, we obtain
$u\le\log(5e/\delta)+\log u$ for $u=(\log M)/v$.
The inequality $\log u\le u/2$ gives \eqref{pack}.

Let $\epsilon_1,\ldots,\epsilon_N$ be independent uniform signs.
For every finite nonempty family $B\subset\R^N$ we have
\begin{equation}\label{rad}
 \EE\max_{b\in B}|\langle\epsilon,b\rangle|
 \le\max_{b\in B}\norm b_2\sqrt{2\log(2|B|)} .
\end{equation}
Indeed, if $r=\max_{b\in B}\norm b_2$, independence and
$\cosh s\le\exp(s^2/2)$ give
$$
 \exp\left(t\,\EE\max_{b\in B}|\langle\epsilon,b\rangle|\right)
 \le\sum_{b\in B\cup(-B)}\EE\exp(t\langle\epsilon,b\rangle)
 \le 2|B|\exp(t^2r^2/2).
$$
Take logarithms, divide by $t$ and minimize over $t>0$.

For each $j\ge0$ choose a maximal $4^{-j}$-separated subfamily
$\mathcal N_j$ of $\mathcal V(A)$, with separation understood strictly.
Choose $\pi_j(u)\in\mathcal N_j$ within distance $4^{-j}$ of $u$.
At level zero the net is a singleton, and when $4^{-j}<1/N$ we have $\pi_j(u)=u$.
For $j\ge1$ the Hamming distance between consecutive representatives is
at most $4^{-j}+4^{1-j}$. Each differing coordinate contributes $4$ to
the squared Euclidean distance, so
$$
 \norm{\pi_j(u)-\pi_{j-1}(u)}_2\le6\sqrt N\,2^{-j}.
$$
Apply \eqref{rad} to the at most $|\mathcal N_j||\mathcal N_{j-1}|$
increments at level $j$. By \eqref{pack} the logarithm of twice this
cardinality is at most $C(v+1)(j+1)$. Adding the increments to the initial
term gives
$$
 \EE\max_{u\in\mathcal V(A)}|\langle\epsilon,u\rangle|
 \le \sqrt N+C\sqrt{N(v+1)}\sum_{j\ge1}2^{-j}\sqrt{j+1}
 \le C'\sqrt{N(v+1)} .
$$
At every $x$ the vector of signs with zero assigned value zero is the average
of the two binary vectors obtained by resolving all ties positively and all
ties negatively. Apply the preceding bound to both families, use
\eqref{vcbound}, and take $b_\gamma=\epsilon_\gamma$ in \eqref{general}.
Since $d(A)\ge1$, we get
$$
 \frac N K\le\EE\sup_{x\in G}
       \left|\sum_{\gamma\in A}\epsilon_\gamma h_\gamma(x)\right|
       \le C\sqrt{N L_D\,d(A)} .
$$
This proves \eqref{proportion}.

\begin{remark}\label{comparison}
For the semicircle test alone, the packing estimate in
\cite[Theorem~1.2]{Eriksson} gives another route to the proportion $c/K^2$.
For a fixed finite $A$, choose one witness for each sign vector with entries
in $\{-1,0,1\}$. Add a common angle $\tau>0$ to all the arguments at
these witnesses, and repeat with $-\tau$. For sufficiently small $\tau$,
all nonzero signs persist and each zero is resolved in opposite ways.
Thus every original vector is the average of the corresponding two strict
sign vectors. These two translated families need not consist of patterns
realized by elements of $G$ itself.

If either translated family shatters $F$ of size $n>0$, let $H\subset\T^n$
be the image of $G$ under the characters of $F$. One translate of $H$ then meets all $2^n$ open products of semicircles.
Choosing the exponential factor in the cited estimate to be at most $2^{n/2}$
gives at least $2^{n/2}$ points in $H$ separated by $\eta\sqrt n$ in
quotient Euclidean distance, for some absolute $\eta>0$. Disjoint balls of radius $\eta\sqrt n/3$ then give
$$
 \frac{1}{|\Sigma_1(F)|}
 \le \int_H \prod_{j=1}^n\cos^2(\pi t_j)\,dm_H(t)
 \le 2^{-n/2}+\exp(-4\eta^2 n/9).
$$
Indeed, the integrand is the squared modulus of
$2^{-n}\prod_{j=1}^n(1+e^{2\pi i t_j})$. Orthogonality identifies the
integral with the probability that two independent uniform subsets of $F$
have the same sum. Cauchy--Schwarz gives the lower bound. By translation
invariance the ball about zero has measure at most $2^{-n/2}$.
On its complement use
$\cos^2(\pi t)\le\exp(-4\,\operatorname{dist}(t,\Z)^2)$.
Thus $|\Sigma_1(F)|$ grows at least exponentially in $n$.
Lemma~\ref{compress} gives $d(F)\ge c n$, with small $n$ handled by
$d(F)\ge1$. The multiscale argument above now applies to both translated
families. Section~\ref{riesz} then gives $S(\Lambda)\lesssim K^2\log(2K)$.
The proof via Proposition~\ref{walsh} is independent of the packing theorem.
\end{remark}

\section{From quasi-independence to the Sidon constant}\label{riesz}

\subsection{Weighted selection}
We use Bourgain's weighted selection lemma
\cite[Section~2, Lemma~3]{Bprod}. If each finite subset $A$ of $\Lambda$
contains a quasi-independent subset of size at least $b|A|$, then for any
nonnegative finitely supported weights $w_\gamma$ there is a quasi-independent
set $Q$ in their support such that
\begin{equation}\label{weights}
                  \sum_{\gamma\in Q}w_\gamma\ge c_0 b\sum_\gamma w_\gamma
\end{equation}
for an absolute $c_0>0$. We recall how the linear dependence on $b$ arises.
Bourgain's preceding lemma~\cite[Section~2, Lemma~2]{Bprod} gives absolute
constants $R>1$ and $c_1>0$ for disjoint quasi-independent blocks of sizes
at least $R$ increasing by factors at least $R$. One can select a fraction
at least $c_1$ from each so that the union is quasi-independent.

Normalize the maximum weight to one, discarding the trivial case of zero
total weight. Group the positive weights into $(2^{-j-1},2^{-j}]$.
Within each group take a quasi-independent subset $B_j$ of proportion $b$
or larger. The retained weight is at least $b/2$ of the total.
Group the nonempty $B_j$ by $R^k\le |B_j|<R^{k+1}$, and within each such
class keep just the block with smallest $j$, say $j_0$.
The class has weight at most $2R^{k+1}2^{-j_0}$ and the chosen block has
weight at least $R^k2^{-j_0-1}$. Thus at least a fraction $1/(4R)$ remains.
Keep the heavier parity of $k$. The resulting block sizes grow by at least
$R$ when ordered increasingly. If a block of size less than $R$ remains,
either take it alone if it carries at least half the remaining weight,
or discard it. Applying the block lemma to the other blocks costs at most
a fixed factor, since the weights within each block differ by at most two.
This yields \eqref{weights}.

\subsection{A truncated Riesz product}
Let $f=\sum_{\gamma\in A}a_\gamma\gamma$ and $W=\sum|a_\gamma|>0$.
Apply \eqref{weights} with $w_\gamma=|a_\gamma|$, and write
$\delta=c_0 b\le1$. For $\gamma\in Q$ choose $z_\gamma$ of modulus one
with $z_\gamma a_\gamma=|a_\gamma|$. Consider the polynomial in real $t$
$$
 P(t)=\int_0^{2\pi}e^{-i\theta}\int_G f(x)
 \prod_{\gamma\in Q}\left(1+t\operatorname{Re}
        (e^{i\theta} z_\gamma\overline{\gamma(x)})\right)\,dx\,
 \frac{d\theta}{2\pi}.
$$
For $|t|\le1$ the product is nonnegative and has integral one by
quasi-independence. In particular $|P(t)|\le\norm{f}_\infty$.
Integration in $\theta$ gives
$$
 P(0)=0,\quad P'(0)=\frac12\sum_{\gamma\in Q}|a_\gamma|
                         \ge\frac{\delta W}{2}.
$$
This phase integration also handles characters of order two.

Write $P(t)=\sum_j p_jt^j$. We next show that $\sum_j|p_j|\le W$.
For a fixed term $a_\nu\nu$ of $f$, Haar integration retains only choices
$\varepsilon\in\{-1,0,1\}^Q$ with $\sum_{\gamma\in Q}\varepsilon_\gamma\gamma=\nu$.
Averaging in $\theta$ imposes the additional condition
$\sum_{\gamma\in Q}\varepsilon_\gamma=1$. Dropping this last condition
after taking absolute values, we bound the contribution of $a_\nu\nu$ by
$$
 |a_\nu|
 \sum_{\substack{\varepsilon\in\{-1,0,1\}^Q\\
                  \sum_\gamma\varepsilon_\gamma\gamma=\nu}}
 2^{-\sum_\gamma|\varepsilon_\gamma|}
 =
 |a_\nu|\int_G\overline{\nu(x)}
        \prod_{\gamma\in Q}(1+\operatorname{Re}\gamma(x))\,dx
 \le |a_\nu|.
$$
The equality counts each representation separately, even when
$\gamma=-\gamma$. The last product is a probability density by
quasi-independence. Summing over $\nu$ gives the asserted bound.

Let $P_h$ be the truncation through degree $h=\lceil4\log_2(4/\delta)\rceil$.
Then $\sup_{|t|\le1/2}|P_h(t)|\le\norm{f}_\infty+2^{-h}W$.
Apply Bernstein's trigonometric inequality to
$\operatorname{Re}P_h((\sin\theta)/2)$ at zero to obtain
$$
 \delta W/2\le P_h'(0)\le2h(\norm f_\infty+2^{-h}W).
$$
For this use of Bernstein's inequality, a real trigonometric polynomial $R$
of degree at most $h$ with $R(0)=0$ satisfies $R'(0)\le h\norm R_\infty$.
Otherwise $R(\theta)-(R'(0)/h)\sin(h\theta)$ alternates strictly in sign at
the $2h$ extrema of the sine. It has a zero between every consecutive pair
on the circle, including the interval across the end of the period.
The zero at the origin has multiplicity at least two, giving more than $2h$
zeros counted with multiplicity.

Since $h\ge8$, we have $2h\le 2^{h/2}$ and hence
$2h\,2^{-h}\le2^{-h/2}\le(\delta/4)^2\le\delta/4$. Absorbing the tail gives
$$
 W\le8h\delta^{-1}\norm f_\infty.
$$
Using \eqref{proportion} with $b=c/(K^2L_D)$, reducing $c$ if necessary,
proves \eqref{constant} and completes the proof of Theorem~\ref{main}.

The auxiliary measure of Sanders \cite{Sanders} gives the same bound directly
from \eqref{weights}. With $\widehat\mu(\gamma)=\int_G\overline{\gamma(x)}\,d\mu(x)$,
take $\widehat\mu(\gamma)=z_\gamma$ on $Q$, $|\widehat\mu|\le\delta/2$ off $Q$
and $\norm\mu\lesssim 1+\log(2/\delta)$. Pairing $\mu$ with $f(-x)$ gives
$\delta W/2\le\left|\int_G f(-x)\,d\mu(x)\right|\le\norm\mu\norm f_\infty$.
The truncation above exhibits the
degree at which the logarithm enters the estimate.

\section{Sharpness of the extraction bound on the circle}\label{examples}

\begin{proof}[Proof of Theorem~\ref{sharp}]
We construct a rectangular array of characters on a torus. The number of
columns controls the loss in the sign estimate. Repeating the array at
different dyadic frequencies reduces the quasi-independent proportion
without increasing that loss. We then realize the strict patterns with
positive integer frequencies.

\medskip
\noindent\textit{The frequency set.}
For positive integers $k,h$ let $t=kh$ and $R=t^2$.
Take the free abelian group on the basis
$u_1,\ldots,u_R,v_1,\ldots,v_k,w$. In this group consider
$$
 A=\{u_i+v_j+\ell w:1\le i\le R,\ 1\le j\le k,\ 0\le\ell<h\}.
$$
The $N=Rt$ elements are distinct. At the index $(i,j,\ell)$ use the test
$p_\gamma(z)=\operatorname{Im}z^{2^\ell}$, of degree at most $2^{h-1}$.

Suppose a quasi-independent subset has size $d$ and uses $d_i$ of the
elements with first index $i$. The $2^d$ subset sums are distinct.
Counting the possible coefficients of the three types of basis elements gives
$$
 2^d\le\prod_{i=1}^R(1+d_i)\,(1+d)^k(1+hd)
       \le(1+d/R)^R(1+d)^k(1+hd).
$$
For $t\ge2$, we have $d\le t^3$ and
$$
 k\log_2(1+d)+\log_2(1+hd)
 \le t(1+3\log_2 t)+1+4\log_2 t\le6t^2.
$$
Thus $d/R\le\log_2(1+d/R)+6$, which implies $d<10R$.
The same bound holds for $t=1$.

\medskip
\noindent\textit{Choosing the signs.}
Write the torus coordinates dual to $u_i,v_j,w$ as $X_i,Y_j,Z$,
measured in turns. Set $Z=0$ and let the $Y_j$ be independent uniform
points of $[0,1)$. Given real coefficients $a_{ij\ell}$, we choose $X_i$
separately for each $i$ to make
\begin{equation}\label{payoff}
 \sum_{i,j,\ell}a_{ij\ell}
 \sgn\sin(2\pi\,2^\ell(X_i+Y_j))
\end{equation}
large. Start with each $X_i=0$. Process $\ell=h-1,h-2,\ldots,0$ in that order.

At the beginning of step $\ell$, each current $X_i$ depends only on the
binary digits of the $Y_j$ in positions $\ell+2,\ell+3,\ldots$.
Conditional on these tails, the signs at this step, before any adjustment,
are independent uniform signs as $j$ varies with $i$ fixed.
Indeed, in $2^\ell Y_j$ the digit in position $\ell+1$ contributes either
zero or one half modulo one. All later digits are fixed under the
conditioning, and the earlier ones contribute integers. Boundary values
can be ignored since the possible adjustments are finitely many dyadic rationals.

For each $i$ choose between keeping $X_i$ and adding $2^{-\ell-1}$.
The addition reverses all the signs for this $i$ at the current step,
leaving previously processed levels unchanged. Choose the option that
makes the current row sum nonnegative, using a fixed rule for ties.
The updated $X_i$ depends only on digits in positions $\ell+1$ and later,
as needed for the next step. Further steps will change $2^\ell X_i$ only
by integers.

For independent uniform signs and real $b_j$, the random sum
$V=\sum_j b_j\epsilon_j$ satisfies
$\EE V^4=3(\sum_j b_j^2)^2-2\sum_j b_j^4$. Since
$\EE |V|^2\le(\EE|V|)^{2/3}(\EE|V|^4)^{1/3}$, we obtain
$\EE |V|\ge(\sum_j b_j^2)^{1/2}/\sqrt3$.
Hence the conditional expectation of the adjusted row sum at level $\ell$
is at least
$$
 \frac1{\sqrt3}\left(\sum_j a_{ij\ell}^2\right)^{1/2}
        \ge\frac1{\sqrt{3k}}\sum_j|a_{ij\ell}|.
$$
Independence across the rows $i$ is unnecessary. Summing and taking expectations
shows that the supremum in \eqref{general} is at least the total absolute
coefficient mass divided by $\sqrt{3k}$. For $k=1$ the choice realizes the
entire mass.

\medskip
\noindent\textit{Passage to integer frequencies.}
There are only finitely many strict sign patterns on this torus.
Choose a witness for each. Every witness has an open neighborhood on which
all its signs are preserved, including perturbations of $Z$.
Let $M=R+k+1$. For all sufficiently large integers $B$, the curve
$$
 x\longmapsto (x,Bx,\ldots,B^{M-1}x)\pmod 1
$$
meets all these neighborhoods. Given $y\in[0,1)^M$ with coordinates indexed
from zero, set
$$
 x=\sum_{j=0}^{M-1}\lfloor B y_j\rfloor B^{-j-1}.
$$
The fractional part of $B^j x$ and $y_j$ lie in the same interval of
the partition into $B$ equal intervals. One $B$ works for the finite
list, with $x$ allowed to vary.

On the dual side this maps the ordered basis to $1,B,\ldots,B^{M-1}$.
For $B>h+1$ all the frequencies in $A$ have distinct positive integer images
by uniqueness of base-$B$ expansions. Every relation is preserved under the
homomorphism, so a quasi-independent subset of the image pulls back to a
quasi-independent subset of $A$. The signs used in \eqref{payoff} were
strict almost surely, so the lower estimate persists on the circle.

Finally choose
$$
 k=\max\{1,\lfloor K^2/3\rfloor\},\quad
 h=1+\lfloor\log_2 D\rfloor .
$$
For $k=1$ the sign constant is one, and for $k>1$ it is at most
$\sqrt{3k}\le K$. We have $k\ge K^2/6$ and $h\ge\frac12\log_2(2D)$,
so $d(A)/|A|\le10/(kh)$ has the asserted order.
When $D=1$ the only test is the sign of the imaginary part.
\end{proof}

\section{The quadratic conjecture for the Sidon constant}\label{extremal}

Return to the test $p_\gamma(z)=\operatorname{Im}z$ for every character.
For $K\ge1$ define
\begin{equation}\label{extremum}
 \Sstar(K)=\sup\{S(A):G\text{ compact abelian},\
          \varnothing\ne A\subset\widehat G\setminus\{0\}\text{ finite},\
          \Kim(A)\le K\}.
\end{equation}
The same supremum is obtained if infinite sets are allowed, since both
inequalities are tested on finite supports.

\begin{proposition}\label{prop:range}
For every $K\ge1$,
\begin{equation}\label{range}
                 K/2<\Sstar(K)\le CK^2\log(2K).
\end{equation}
\end{proposition}

\begin{proof}
The upper bound is Theorem~\ref{main}. For the lower bound, fix an integer
$m\ge0$, write $E=(\Z/2\Z)^m$ and let $G=(\Z/4\Z)\times E\times E$.
Consider the $2^{2m}$ characters
$$
 \gamma_{u,v}(t,x,y)=i^t(-1)^{u\cdot x+v\cdot y},\quad u,v\in E,
$$
where the dot products take values in $\Z/2\Z$. Denote their set by $A_m$.
For real coefficients the supremum in \eqref{sign} is exactly the supremum
of the corresponding Walsh polynomial on $E\times E$. Indeed, the sign
of the imaginary part is zero for even $t$ and equals the Walsh character
or its negative for odd $t$. For complex coefficients the common factor
$i^t$ drops out of the absolute value in \eqref{sidon}.
Parseval's identity and Cauchy--Schwarz therefore bound both constants
by $2^m$.

For the real coefficients $a_{u,v}=(-1)^{u\cdot v}$, summation first in $v$
gives
$$
 \sum_{u,v\in E}(-1)^{u\cdot v+u\cdot x+v\cdot y}
 =\sum_{u\in E}(-1)^{u\cdot x}2^m\mathbf 1_{\{u=y\}}
 =2^m(-1)^{x\cdot y}.
$$
The coefficient mass is $2^{2m}$, so $\Kim(A_m)=S(A_m)=2^m$.
Taking $m=\lfloor\log_2 K\rfloor$ proves the lower bound.
\end{proof}

\pdfbookmark[2]{Quadratic growth conjecture}{quadratic-growth}
\begin{conjecture}[Quadratic growth]\label{conj:quadratic}
There are absolute constants $c,C>0$ such that for all $K\ge1$,
\begin{equation}\label{quadratic}
                    \boxed{cK^2\le \Sstar(K)\le CK^2.}
\end{equation}
\end{conjecture}

The upper estimate in \eqref{quadratic} asks whether the logarithm in
\eqref{range} can be removed. The lower estimate asks for examples with
$\Kim(A)\le K$ and $S(A)\gtrsim K^2$ for every sufficiently large $K$.
Both estimates remain conjectural here.

To see the distinction between this problem and sharpness in
\eqref{proportion}, consider the torus construction in Section~\ref{examples}
before the passage to integer frequencies. When $h=1$ it consists of
$A=\{u_i+v_j:1\le i\le k^2,\ 1\le j\le k\}$, with $d(A)/|A|\le10/k$.
Nevertheless, $S(A)\le\sqrt{3k}$. Indeed, for any complex array $(a_{ij})$,
$$
 \begin{aligned}
 \sup_{|z_i|=|w_j|=1}\left|\sum_{i,j}a_{ij}z_iw_j\right|
 &=\sup_{|w_j|=1}\sum_i\left|\sum_j a_{ij}w_j\right|\\
 &\ge\EE\sum_i\left|\sum_j a_{ij}\epsilon_j\right|
 \ge\frac1{\sqrt{3k}}\sum_{i,j}|a_{ij}|.
 \end{aligned}
$$
Here the $\epsilon_j$ are independent uniform signs. The fourth moment
bound used in Section~\ref{examples} extends to complex coefficients,
since expansion gives
$\EE|\sum_j b_j\epsilon_j|^4
=2(\sum_j|b_j|^2)^2+|\sum_j b_j^2|^2-2\sum_j|b_j|^4$.
Thus, with $K=\sqrt{3k}$, this family attains the order $K^{-2}$
in the extraction bound while its Sidon constant is at most $K$.

The same distinction persists for the integer frequencies if we take the
base $B$ in Section~\ref{examples} sufficiently large. Indeed, approximating
each torus coordinate to within $1/B$ of a turn changes each product $z_iw_j$
by at most $4\pi/B$. The supremum on the circle is therefore at least
$(1/K-4\pi/B)\sum_{i,j}|a_{ij}|$. For $B\ge8\pi K$ this gives a Sidon
constant at most $2K$.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{\refname}
\small

\bibitem{Bsign}
J. Bourgain, $\ell^1$ sequences generated by Sidon sets, J. London Math. Soc. (2)
\textbf{29} (1984), no. 2, 283--288.

\vspace{-0.3cm}

\bibitem{Bprod}
J. Bourgain, Sidon sets and Riesz products, Ann. Inst. Fourier (Grenoble)
\textbf{35} (1985), no. 1, 137--148.

\vspace{-0.3cm}

\bibitem{DG}
M. D\'echamps-Gondim, Analyse harmonique, analyse complexe et g\'eom\'etrie
des espaces de Banach (d'apr\`es Jean Bourgain), in \textit{S\'eminaire Bourbaki},
Exp. No. 623, Ast\'erisque \textbf{121--122} (1985), 171--195.

\vspace{-0.3cm}

\bibitem{Eriksson}
L. Eriksson, The converse of Bourgain's sign-sequence theorem. Orthants, relation
lattices and entropy of characters, AIRR working paper,
\href{https://airr.science/papers/ARR-2026-4ZYPFCET0B93P83H/}{ARR-2026-4ZYPFCET0B93P83H},
version 1, December 16, 2026.

\vspace{-0.3cm}

\bibitem{Forster}
J. Forster, A linear lower bound on the unbounded error probabilistic communication
complexity, J. Comput. System Sci. \textbf{65} (2002), no. 4, 612--625.

\vspace{-0.3cm}

\bibitem{Bank}
P. Ivanisvili (curator), Converse of Bourgain's sign-sequence theorem for Sidon sets,
\href{https://github.com/paatai/bourgain-problems/blob/8769f2da105912f082b8c2f320897a86ef81c0b0/problems/p028-converse-bourgain-s-sign-sequence-theorem-sidon/problem.pdf}{Problem P028}
in \textit{Open problems from Jean Bourgain's papers}, December 6, 2026.

\vspace{-0.3cm}

\bibitem{Hunt}
P. Ivanisvili (curator), \textit{Open problems from Jean Bourgain's papers},
\href{https://github.com/paatai/bourgain-problems/blob/8769f2da105912f082b8c2f320897a86ef81c0b0/source/hunt-2026-12-20/targets/sign-converse/CONSTRUCTOR.md}{research notes on the sign converse},
Sections 2 and 8, GitHub snapshot 8769f2d, December 2026.

\vspace{-0.3cm}

\bibitem{Lewko}
M. Lewko,
\href{https://github.com/mrklwk/sidon-decomposition/blob/da9acc7e8752b9d75def28d6ed71bece592f771b/AnalyticArguments.md}{The analytic parts of the Sidon decomposition theorem},
Section 1, GitHub snapshot da9acc7, 2026.

\vspace{-0.3cm}

\bibitem{Pisier}
G. Pisier, Arithmetic characterizations of Sidon sets, Bull. Amer. Math. Soc. (N.S.)
\textbf{8} (1983), no. 1, 87--89.

\vspace{-0.3cm}

\bibitem{Review}
G. Pisier, Review of J. Bourgain, $\ell^1$ sequences generated by Sidon sets,
Zbl 0553.43002.

\vspace{-0.3cm}

\bibitem{Sanders}
T. Sanders, The Littlewood--Gowers problem, J. Anal. Math. \textbf{101} (2007), 123--162.

\vspace{-0.3cm}

\bibitem{Sauer}
N. Sauer, On the density of families of sets, J. Combin. Theory Ser. A
\textbf{13} (1972), no. 1, 145--147.
\end{thebibliography}
\end{document}